\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\hypersetup{hidelinks,pdftitle={A Proof of the Two-Body Conjectures of Carlen, Lieb and Reuvers},pdfauthor={Felix Dongting Fei}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\V}{\mathcal V}
\newcommand{\CC}{\mathcal C}
\newcommand{\loss}{\mathcal L}
\newcommand{\Gph}{G_{\rm ph}}
\newcommand{\lift}[2]{\widehat{#1}^{(#2)}}
\newcommand{\mn}{\mathfrak m}
\theoremstyle{thmstyleone}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks
\begin{document}
\title[The Two-Body Conjectures of Carlen, Lieb and Reuvers]{A Proof of the Two-Body Conjectures of Carlen, Lieb and Reuvers}
\author*[1]{\fnm{Felix Dongting} \sur{Fei}}
\email{felix.d.fei@gmail.com}
\affil*[1]{\orgaddress{\city{London}, \country{United Kingdom}}\\
ORCID \href{https://orcid.org/0009-0000-8891-7101}{0009-0000-8891-7101}}
\abstract{We prove the sharp two-body purity and entropy conjectures of Carlen, Lieb and Reuvers.
For any pure or mixed state of $N\ge2$ fermions on a finite-dimensional or
separable infinite-dimensional one-particle Hilbert space, the trace-one
two-particle marginal $\gamma_2$ satisfies $\Tr\gamma_2^2\le\binom N2^{-1}$
and $S(\gamma_2)\ge\log\binom N2$. Equality in either bound holds precisely
for pure Slater determinants when $N\ge3$ and for all pure states when $N=2$.
We proceed by induction on the particle number. In the induction step
($N\ge4$), we maximize the purity over all orbital dimensions at once.
A compactness argument shows that the supremum is attained and that every
maximizing vector is supported on finitely many orbitals. We can therefore
rotate occupied orbitals into arbitrarily many newly adjoined empty orbitals.
Removing the components with two or more of these new orbitals and computing
the resulting loss of purity in two ways yields an identity for the second
variation. This identity bounds the one-body covariance and, together with
a variation within the original orbital space, excludes every non-Slater
maximizer in the induction step.}
\maketitle

\section{The two-body bounds}

Carlen, Lieb and Reuvers conjectured that Slater determinants minimize
the von Neumann entropy and maximize the purity of the two-particle
marginal of a fermionic state \cite[Conjectures~2.4 and~2.5]{CLR}.
For the one-particle marginal, the Pauli bound controls each eigenvalue
separately. The two-particle marginal of a Yang pairing state \cite{Yang}
can have a larger leading eigenvalue than that of a Slater determinant.
We show that Slater determinants nevertheless maximize the sum of the
squared eigenvalues of the two-particle marginal.

Fix an integer $N\ge2$ and let $\HH$ be a complex one-particle Hilbert
space of dimension at least $N$.
An $N$-fermion state is a positive trace-class operator $\rho$ of trace one
on $\Lambda^N\HH$, where $\Lambda^N\HH$ is embedded isometrically in
$\HH^{\otimes N}$. We normalize the exterior product so that the wedge
of orthonormal vectors has norm one. For $1\le k\le N$, write $\gamma_k=\Tr_{k+1,\ldots,N}\rho$
for the trace-one $k$-particle marginal on $\Lambda^k\HH$ and set
$C_n=\binom n2$ for $n\ge0$, with $C_0=C_1=0$.

\begin{theorem}\label{th:main}
Let $N\ge2$ and let $\HH$ be finite-dimensional or separable infinite-dimensional
with $\dim\HH\ge N$. For every $N$-fermion state,
\[
 \Tr\gamma_2^2\le C_N^{-1},\qquad
 S(\gamma_2)=-\Tr(\gamma_2\log\gamma_2)\ge\log C_N .
\]
Here $0\log 0=0$, and the entropy may be infinite.
Equality in either inequality holds precisely for pure Slater determinants
when $N\ge3$ and for all pure states when $N=2$.
\end{theorem}

Christiansen \cite{ChristiansenHS} proved the Hilbert--Schmidt bound
$\Tr\gamma_2^2=O(N^{-2})$, establishing the asymptotic entropy bound
conjectured in \cite[Conjecture~2.6]{CLR}. Visconti \cite{Visconti} extended
the purity estimate to $\Tr\gamma_k^2=O(N^{-k})$ for each fixed $k$.
For $k=2$, Theorem~\ref{th:main} gives the sharp bound $1/C_N$ and
characterizes equality for every $N\ge2$.

\subsection{Normalization and induction}

On the $n$-particle sector let $\Gamma_k(\rho)=\binom nk\Tr_{k+1,\ldots,n}\rho$,
extended linearly to trace-class operators and set to zero for $k>n$. Write
$\Gamma_k(\psi)=\Gamma_k(|\psi\rangle\langle\psi|)$, including for unnormalized
vectors. A $k$-body operator $A$ has lift $\lift A n$ defined by
$\langle\psi,\lift A n\psi\rangle=\Tr(A\Gamma_k(\psi))$. In particular
$\|\lift A n\|_{\op}\le\binom nk\|A\|_{\op}$. The lift of a one-body operator
is the sum of its actions on the $n$ slots.

Our inner products are linear in the second variable. Write $a_i,a_i^*$ for the
annihilation and creation operators in an orthonormal basis and $a_I=a_{i_k}\cdots a_{i_1}$
for $I=(i_1<\cdots<i_k)$. In the ordered Slater basis set
$T_k\bar e_I=a_I\psi$ on $\Lambda^k\overline{\HH}$. Expansion across the
$k\mid(n-k)$ cut gives
\begin{equation}\label{eq:deletions}
 (\Gamma_k(\psi))_{IJ}=\langle a_J\psi,a_I\psi\rangle,\quad
 T_k^*T_k=\overline{\Gamma_k(\psi)},\quad T_kT_k^*=\Gamma_{n-k}(\psi).
\end{equation}
Thus the two complementary marginals have identical nonzero spectra.
The canonical anticommutation relations give $0\le\Gamma_1(\psi)\le I$ for
a unit vector. Its eigenvalues (the occupations) sum to $n$ and are all zero or one if
and only if $\psi$ is a Slater determinant, since the occupied
$n$-dimensional subspace then has a one-dimensional top exterior power.

For unit vectors put
\[
 F_n(\psi)=\Tr\Gamma_2(\psi)^2,\qquad
 \mn_n=\sup_{\dim\HH<\infty,\ \psi\in\Lambda^n\HH} F_n(\psi).
\]
In this normalization, the two-body marginal of a Slater determinant is
a projection of rank $C_n$, so $C_n\le\mn_n\le C_n^2$.
The supremum is unchanged on a countably infinite orbital space, since
normalized projections onto increasing finite-dimensional orbital spaces
with dense union converge in norm and the partial trace is continuous in
trace norm. By convexity of the
squared Hilbert--Schmidt norm, the bound $\mn_n$ also holds for density
operators, including reductions of states with an auxiliary factor.

We prove $\mn_N=C_N$ for $N\ge2$ by induction and characterize the
maximizing vectors. For $N=2$ the complementary marginal is the scalar
$1$, so every pure state attains $\mn_2=C_2=1$. For $N=3$ it is $\Gamma_1$,
whose squared Hilbert--Schmidt norm is at most $3=C_3$, with equality
exactly for Slater determinants. For the induction step we need the freedom
to add empty orbitals. We therefore maximize over all orbital dimensions
simultaneously.

\section{Maximization over all orbital dimensions}\label{sec:compact}

\begin{proposition}\label{prop:compact}
Let $N\ge4$ and assume $\mn_n=C_n$ for $2\le n<N$.
On a separable infinite-dimensional one-particle space, $\mn_N$ is attained,
and every maximizing vector belongs to $\Lambda^N K$ for some
finite-dimensional subspace $K$.
\end{proposition}

We work under these hypotheses throughout the induction step.
The difficulty is that many small occupations can together support a
two-body eigenvalue of order one. We isolate the corresponding pair modes
and estimate their contribution before passing to the limit.

\subsection{A bound for fermions coupled to pair modes}

We use the pair bound $\|\Gamma_2\|_{\op}\le\lfloor n/2\rfloor$ on the
$n$-fermion sector. Any unit two-form admits an expansion
$\sum_\alpha c_\alpha e_\alpha\wedge f_\alpha$ in mutually orthogonal
orbital pairs with $\sum_\alpha|c_\alpha|^2=1$.
In finite dimension, maximize the overlap with a single unit wedge.
Varying either orbital shows that the residual is orthogonal to all wedges
involving that pair, so we can continue on the orthogonal complement.
The infinite-dimensional case follows by approximation.
By Cauchy--Schwarz, the squared deletion norm is bounded by
$\sum_\alpha\|a_{f_\alpha}a_{e_\alpha}\psi\|^2$, and each basis determinant
contains at most $\lfloor n/2\rfloor$ complete pairs.

Let $K$ be a fermionic orbital space, $B$ a finite-dimensional space of
bosonic modes, and $V$ an auxiliary space. Count each boson as two particles.
For a unit vector in
\[
 \bigoplus_{s=0}^{\lfloor M/2\rfloor}
  \Lambda^{M-2s}K\otimes\operatorname{Sym}^s B\otimes V,\qquad M\le N,
\]
form the Gram matrix $\mathcal G$ of the vectors obtained by deleting
either a fermion pair or one boson. Denote the sector probabilities by $w_s$,
the mean boson number by $\mu=\sum_s sw_s$, and put $q=\lfloor M/2\rfloor$.

\begin{lemma}\label{lem:hybrid}
If $M=N$, then $\Tr\mathcal G^2\le\mn_N-\mu$.
If $M<N$, then $\Tr\mathcal G^2\le C_M$.
\end{lemma}
\begin{proof}
Write $A,D$ for the fermion and boson diagonal blocks and $X$ for the
off-diagonal block. Clearly $\|D\|_{\HS}\le\Tr D=\mu$.
Only a pair deletion from sector $s$ and a boson deletion from sector $s+1$
can have a nonzero inner product. The former map has squared operator norm
at most $(q-s)w_s$ by the pair bound, and the latter has squared Hilbert--Schmidt
norm $(s+1)w_{s+1}$. Thus
\[
 \|X\|_{\HS}\le\sum_{s<q}\sqrt{(q-s)w_s(s+1)w_{s+1}}
 \le\sqrt{(q-\mu)\mu}.
\]
For $M=2q\ge2$, the triangle inequality and induction give
$\|A\|_{\HS}\le(1-\mu/q)\sqrt{\mn_M}$, since
$\sqrt{C_{2k}}/k=\sqrt{2-1/k}$ increases for $k\ge1$. It follows that
\[
 \Tr\mathcal G^2\le \mn_M-(\mn_M-q^2)(2\mu/q-\mu^2/q^2).
\]
Here $\mn_M-q^2\ge q(q-1)$, giving a loss of at least $\mu$ if $M=N$.
For $M=2q+1\ge3$, convexity gives
$\|A\|_{\HS}^2\le\mn_M-(2q+1)\mu$, since for $1\le s\le q$,
$C_M-C_{M-2s}=(4q+1)s-2s^2\ge(2q+1)s$. Adding the other blocks yields
$\Tr\mathcal G^2\le\mn_M-\mu-\mu^2$. For $M=0,1$ the Gram matrix vanishes.
\end{proof}

\subsection{Compactness of maximizing sequences}

Choose a maximizing sequence $\psi_j$ with finite orbital support in a
common countable orbital space, and rotate each vector so that its natural
orbitals are ordered by decreasing occupation. Passing to a subsequence,
we may assume that $\lambda_{ij}\to\lambda_i$ for each $i$.
We show that the missing occupation
$\delta=N-\sum_i\lambda_i$ is zero.

Choose integers $R_j\to\infty$ sufficiently slowly that
\[
 \sum_{i\le R_j}\lambda_{ij}\longrightarrow\sum_i\lambda_i,\qquad
 R_j\lambda_{R_j+1,j}\longrightarrow0 .
\]
This follows by diagonal selection since $R\lambda_{R+1}\to0$ for a decreasing
summable sequence. Call the first $R_j$ orbitals the core and the rest the tail.

Fix $\varepsilon>0$. Retain all core pairs and the eigenvectors $u_{aj}$ of
the tail-pair compression of $\Gamma_2(\psi_j)$ with eigenvalue greater than
$\varepsilon$. There are at most $C_N/\varepsilon$ such modes, so along a
subsequence their number $b$ is constant. The compression to pairs with
one core and one tail orbital has norm at most $R_j\lambda_{R_j+1,j}$.
Any unit vector in this sector has a Schmidt expansion over at most $R_j$
orthogonal pairs, so Cauchy--Schwarz bounds its squared deletion norm by the
sum of the corresponding tail occupations. By positivity, the discarded
diagonal block thus has norm at most $\varepsilon+o(1)$.
For any positive block matrix with diagonal blocks $A,D$ and off-diagonal block $X$, we have
$XX^*\le\|D\|_{\op}A$. Discarding $D$ and the cross terms therefore decreases
the squared Hilbert--Schmidt norm by at most $2\|D\|_{\op}(\Tr A+\Tr D)$.
Here the loss is at most $2C_N(\varepsilon+o(1))$.

Write $P_j$ for the tail projection. Contracting the tail-pair compression
over the tail indices alone gives
\[
 \varepsilon\Gamma_1(u_{aj})\le
 \Gamma_1\big((\Lambda^2P_j)\Gamma_2(\psi_j)(\Lambda^2P_j)\big)
 \le (N-1)P_j\Gamma_1(\psi_j)P_j .
\]
The second inequality follows by restoring the positive semidefinite terms
from contraction over the core orbitals.
In particular $\|\Gamma_1(u_{aj})\|_{\op}\to0$. If $b_{aj}$ annihilates
$u_{aj}$ and $U_{aj}$ is its skew coefficient matrix, the anticommutation
relations give, on the tail sector of degree $t$,
\[
 [b_{aj},b_{cj}^*]=\delta_{ac}I-\lift{U_{cj}U_{aj}^*}t,\qquad
 U_{aj}U_{aj}^*=\Gamma_1(u_{aj}).
\]
The error has norm at most $t\|U_{cj}\|_{\op}\|U_{aj}\|_{\op}=o(1)$
for every fixed $t$. Pair annihilators commute with one another.

We describe the limiting space explicitly. With core indices listed first,
expand $\psi_j$ in core determinants with tail coefficients $\xi_{I,j}$,
setting $\xi_{I,j}=0$ for missing labels. Apply every finite word in the $b_{aj}$
and their adjoints to each such coefficient. At any fixed degree, the pair bound gives a uniform bound on the annihilation
operators and hence on their adjoints. Along a diagonal
subsequence all inner products of these countably many vectors of equal
degree converge. At degree $t$ take the formal span with this limiting
inner product, quotient by the null space and complete to obtain $L_t$.
Carry out this construction for every $t\ge0$ and set $L_t=0$ for $t<0$. The uniform bounds
allow the maps to descend to $b_a:L_t\to L_{t-2}$ and their adjoints,
now satisfying $[b_a,b_c^*]=\delta_{ac}I$ exactly.

Put $V_\ell=\bigcap_a\ker(b_a|_{L_\ell})$. The commutation relations give
\begin{equation}\label{eq:fock}
 L_t=\bigoplus_{\ell+2s=t}\operatorname{Sym}^s\mathbb C^b\otimes V_\ell .
\end{equation}
For each multi-index $\alpha$, $(b^*)^\alpha/\sqrt{\alpha!}$ maps the closed
space $V_\ell$ isometrically onto the summand of occupation $\alpha$. Commuting annihilators past creators
gives orthogonality for distinct occupations or vacuum degrees.
By induction on $t$, the terms with $s>0$ span $\sum_a b_a^* L_{t-2}$.
For fixed $t$, there are only finitely many occupations, so the orthogonal
sum of the subspaces with $s>0$ is closed and has orthogonal complement
$V_t$. This proves \eqref{eq:fock} with the usual bosonic action.

The limiting coefficients define a unit vector in
$\bigoplus_{n+t=N}\Lambda^n\ell^2\otimes L_t$. To see this, restrict the
core labels to the first $r$ orbitals. The loss in squared norm is at most
$\sum_{r<i\le R_j}\lambda_{ij}$. As $j\to\infty$, this bound tends to
$\sum_{i>r}\lambda_i$, which in turn tends to zero as $r\to\infty$.
The mean tail degree of the limiting vector is therefore $\delta$.

Let $\mathcal G_j$ be the retained Gram matrix, extended by zero on missing
core pairs. Its entries converge to the corresponding pair and boson entries
for the limiting vector. Indeed, truncating the core expansion at $r$
reduces each entry to a finite sum of the defining inner products, and the
uniform deletion bounds then allow us to remove the truncation.

To prove convergence of the squared Hilbert--Schmidt norms, let $Q_r$
project onto the pairs among the first $r$ core orbitals, together with
all $b$ retained tail modes. The discarded pairs have total diagonal weight
at most $(N-1)\sum_{r<i\le R_j}\lambda_{ij}$. Since $\Tr\mathcal G_j\le C_N$,
the block estimate above gives
\[
 0\le \|\mathcal G_j\|_{\HS}^2-\|Q_r\mathcal G_jQ_r\|_{\HS}^2
 \le 2C_N(N-1)\sum_{r<i\le R_j}\lambda_{ij}.
\]
For each fixed $r$, entrywise convergence on the finite block suffices.
The right-hand side tends to zero as we let $j\to\infty$ first and then
$r\to\infty$.

Both kinds of deletion preserve $\ell$ in \eqref{eq:fock}. The limiting
Gram matrix is therefore a convex combination of the Gram matrices in
Lemma~\ref{lem:hybrid} with $M=N-\ell$. For $\ell=0$, the loss from
$\mn_N$ is at least half the mean tail degree $2\mu$. For $\ell>0$,
the loss is at least $C_N-C_{N-1}=N-1$, which is again at least half the
mean tail degree $\ell+2\mu$. By convexity,
\[
 \mn_N=\lim_j F_N(\psi_j)\le\mn_N-\delta/2+2C_N\varepsilon .
\]
The construction applies for each $\varepsilon>0$, so $\delta=0$.
Projection onto the first $r$ orbitals now loses at most
$\sum_{i>r}\lambda_{ij}$ in squared norm. Passing to a further diagonal subsequence
yields strong convergence to a unit vector attaining $\mn_N$.

\subsection{One empty orbital and the support of a maximizer}

Let $\psi$ be any maximizer, $F=\mn_N$, $m=N-1$,
$\Gph=\Gamma_2(\psi)$ and $R_*=\Gamma_{N-2}(\psi)$. Enlarge the orbital space by any finite-dimensional space $E$ of empty
orbitals. The supremum remains $F$. We call the original orbitals old
and those in $E$ new.
For an old unit $N$-form $\eta$ and a unit vector
$\Phi=\sum_i f_i\wedge\phi_i$ with orthonormal $f_i\in E$ and old
$(N-1)$-forms $\phi_i$, put $\rho_\Phi=\sum_i|\phi_i\rangle\langle\phi_i|$.
Define
\[
 B(\rho,\eta)=\Tr\big(\Gamma_2(\rho)\Gamma_2(\eta)\big)
       +\Tr\big(\Gamma_{N-2}(\rho)\Gamma_{N-2}(\eta)\big).
\]
Splitting the pair labels according to the number of new orbitals gives
\begin{equation}\label{eq:split}
\begin{aligned}
 F_N(\sqrt{1-s}\,\eta+\sqrt s\,\Phi)
 &= (1-s)^2 F_N(\eta)+2s(1-s)B(\rho_\Phi,\eta)+s^2 F_N(\Phi),\\
 F_N(\Phi)&=\|\Gamma_2(\rho_\Phi)\|_{\HS}^2+
              \|\Gamma_{N-2}(\rho_\Phi)\|_{\HS}^2 .
\end{aligned}
\end{equation}
Deleting two old orbitals from $\Phi$ leaves one new orbital,
whereas deleting a mixed pair leaves none. The latter deletion map has
columns $a_j\phi_i$ up to sign, so its product with its adjoint is
$\Gamma_{N-2}(\rho_\Phi)$. The cross block comes from these columns and
the pair deletions of $\eta$. Its squared norm, after factoring out $s(1-s)$,
is the second trace in $B$ by \eqref{eq:deletions}.

On the $m$-particle space put
$K_*=\lift{\Gph}m+\lift{R_*}m$. Then $B(\rho,\psi)=\Tr(\rho K_*)$.
Taking $\Phi=f\wedge\phi$ and differentiating \eqref{eq:split} at $s=0$
gives $K_*\le FI$. Counting successive deletions yields
$\Gamma_k(\Gamma_m(\psi))=\binom{N-k}{m-k}\Gamma_k(\psi)$.
Thus $\Tr(\Gamma_m(\psi)K_*)=(N-2)F+2F=NF$, and
\begin{equation}\label{eq:kernel}
 K_*T_1=FT_1 .
\end{equation}
Here $\Gamma_m(\psi)=T_1T_1^*$ has trace $N$.

Compress $\Gph$ and $R_*$ to exterior powers of a finite orbital core and
lift the compressions to degree $m$. Their sum converges in operator norm
to $K_*$ as the core increases, by trace-class approximation and the lift
bound. Outside the finite-dimensional all-core sector the core contains
$n\le N-2$ particles. On this block the first lift has norm at most
$\sqrt{F C_n}$ by induction and Hilbert--Schmidt Cauchy--Schwarz.
The second vanishes unless $n=N-2$, in which case its norm is at most
$\lfloor N/2\rfloor$ by \eqref{eq:deletions} and the pair bound. Since
\[
 F-\sqrt{F C_{N-2}}\ge (F-C_{N-2})/2
 \ge N-\tfrac32>\lfloor N/2\rfloor ,
\]
the $F$-eigenspace of $K_*$ is finite-dimensional. Otherwise it would
contain a unit vector orthogonal to the all-core sector for every core,
contradicting norm convergence. By \eqref{eq:kernel}, $T_1$ has finite rank. The support of
$\Gamma_1(\psi)$ is therefore finite-dimensional, and every orbital
orthogonal to it has zero occupation. This proves
Proposition~\ref{prop:compact}.

\section{Rotations into empty orbitals}\label{sec:rotation}

We work on the finite orbital support of a maximizer $\psi$ and its finite-dimensional enlargements.
We use deletion coordinates
\[
 h=T_1^*T_1,\qquad G=T_2^*T_2=\overline{\Gph},\qquad T_2T_2^*=R_* .
\]
Choose a natural basis, so $h$ is real diagonal. A Hermitian operator $H$
on the conjugate orbital space acts on the physical orbital space as $\bar H$. Put
\[
 A_H=\lift{\bar H}N,\quad \beta=\Tr(hH),\quad
 \xi=-\tfrac12(A_H-\beta)\psi,\quad \rho_H=T_1HT_1^* .
\]
For $\Re\langle\psi,\zeta\rangle=0$ define the quadratic loss $\loss(\zeta)$ by
\[
 F_N\left(\frac{\psi+t\zeta}{\|\psi+t\zeta\|}\right)
       = F-t^2\loss(\zeta)+o(t^2).
\]
At a maximum $\loss$ is a positive semidefinite real quadratic form.
Write $\loss(\cdot,\cdot)$ for its polarization. By stationarity, the second-order loss is the same along any curve on the unit sphere with tangent $\zeta$.

\begin{proposition}\label{prop:vacuum}
Set
\[
 Z=T_2^*\lift{\Gph}{N-2}T_2,\qquad
 Y_*=FG-G^2-Z .
\]
For every Hermitian $H$,
\begin{equation}\label{eq:vacuum}
 \loss(\xi)=F\beta^2-\|\Gamma_2(\rho_H)\|_{\HS}^2
      -\|\Gamma_{N-2}(\rho_H)\|_{\HS}^2
      -2\Tr(Y_*\Lambda^2 H).
\end{equation}
Here $\Lambda^2 H$ is the multiplicative exterior square.
\end{proposition}
\begin{proof}
First rotate a single unit orbital $e$ into an empty orbital $f$ by angle
$\vartheta$. For a unit vector $\eta$ in the original space put $n_e=a_e^*a_e$,
$\lambda(\eta)=\|a_e\eta\|^2$ and
$\zeta_e(\eta)=-(n_e-\lambda(\eta))\eta$.
With $\tau=1-\cos\vartheta$, the old component is $(I-\tau n_e)\eta$.
Its normalization has derivative $\zeta_e(\eta)$ at $\tau=0$.
The new component is $\sin\vartheta\, f\wedge a_e\eta$.
Purity is constant under the rotation. Differentiating \eqref{eq:split}
in $\tau$ gives
\[
 dF_N(\eta)[\zeta_e(\eta)]
 =4\big(\lambda(\eta) F_N(\eta)-B(|a_e\eta\rangle\langle a_e\eta|,\eta)\big).
\]
Differentiate once more, now in $\eta$ at $\psi$ along a tangent $\zeta$ in this space.
Stationarity on the sphere eliminates the derivative of the tangent field,
leaving $-2\loss(\zeta_e(\psi),\zeta)$ on the left.
On the right, \eqref{eq:kernel} makes the derivative in the first argument
of $B$ equal to $F\,d\lambda(\psi)[\zeta]$. Consequently
\begin{equation}\label{eq:rankone}
 \loss(\zeta_e(\psi),\zeta)
 =2\,d_2B(|a_e\psi\rangle\langle a_e\psi|,\psi)[\zeta] ,
\end{equation}
where $d_2$ differentiates the second argument. This formula also covers
$\lambda(\psi)=0$.

Now let $H>0$ and diagonalize $\bar H$ in a physical basis $e_i$, with
eigenvalues $d_i$. We need not diagonalize $h$ in this basis. Rotate
$e_i$ to $\sqrt{1-td_i}\,e_i+\sqrt{td_i}\,f_i$ with orthonormal new orbitals
$f_i$. Denote the induced unitary by $U_t$. From $U_t\psi$ remove every
component with at least two new orbitals, and normalize the remainder to
obtain $v_t$. We compute the resulting loss of purity in two ways.

In \eqref{eq:split} the normalized old component has tangent $\xi$, and
$s=\beta t+O(t^2)$. The normalized one-orbital component is
\[
 \Phi_t=\Phi_0+O(t),\qquad
 \Phi_0=\beta^{-1/2}\sum_i\sqrt{d_i}\, f_i\wedge a_{e_i}\psi,\qquad
 \rho_{\Phi_0}=\rho_H/\beta .
\]
By \eqref{eq:kernel}, $F-B(\rho_{\Phi_t},\psi)=O(t^2)$, since each coefficient
of $\Phi_0$ lies in $\ker(FI-K_*)$ and $\Phi_t-\Phi_0=O(t)$.
As $\xi=\tfrac12\sum_i d_i\zeta_{e_i}(\psi)$, summing \eqref{eq:rankone}
gives $d_2B(\rho_H,\psi)[\xi]=\loss(\xi)$. It follows from
\eqref{eq:split} that
\begin{equation}\label{eq:lossone}
 \lim_{t\downarrow0}\frac{F-F_N(v_t)}{t^2}
 =\beta^2 F-\|\Gamma_2(\rho_H)\|_{\HS}^2-
       \|\Gamma_{N-2}(\rho_H)\|_{\HS}^2-\loss(\xi).
\end{equation}

On the other hand the removed component is $t\Xi+O(t^{3/2})$, where
\[
 \Xi=\sum_{i<j} f_i\wedge f_j\wedge \chi_{ij},\qquad
 \chi_{ij}=\sqrt{d_i d_j}\,a_{e_j}a_{e_i}\psi .
\]
Since $U_t-I=O(\sqrt t)$ and normalization changes the vector by $O(t^2)$ in norm,
we have \mbox{$U_t^*v_t=\psi-t\Xi+O(t^{3/2})$}. By unitary invariance and
stationarity on the unit sphere, only the tangent vector $-\Xi$ contributes
to the second-order loss. Thus the left-hand side of \eqref{eq:lossone}
equals $\loss(-\Xi)=\loss(\Xi)$. For a variation with two new orbitals,
the only pair coherence with $\psi$ joins an old pair to a new pair. For the new
pair $(i,j)$, its squared norm is $\|T_2^*\chi_{ij}\|^2$, and the two adjoint blocks contribute a factor of two. The old diagonal block contributes
the expectation of $\lift{\Gph}{N-2}$ on each $\chi_{ij}$. Thus
\[
 \loss(\Xi)=2\sum_{i<j}\langle\chi_{ij},
  (FI-\lift{\Gph}{N-2}-R_*)\chi_{ij}\rangle
 =2\Tr(Y_*\Lambda^2 H).
\]
This proves \eqref{eq:vacuum} for positive definite $H$. Both sides are
real quadratic polynomials in the real and imaginary parts of the entries of $H$, so the identity
holds for every Hermitian $H$.
\end{proof}

\section{A covariance bound from the second variation}\label{sec:cov}

We now use the sign of the left side of \eqref{eq:vacuum}. For a pair
matrix $Q$, extend its entries by antisymmetry in each pair and define
\[
 \CC(Q)_{ij}=\sum_k Q_{ik;jk},\qquad
 \Phi(Q)_{ij,kl}=Q_{il;jk}.
\]
The adjoint of the contraction $\CC$ is the additive pair lift. The
rearranged matrix $\Phi(Q)$ acts on one-body matrices with the
Hilbert--Schmidt inner product. If $Q$ is Hermitian, $\Phi(Q)$ is self-adjoint,
preserves Hermitian matrices and satisfies
\begin{equation}\label{eq:realign}
 \langle H,\Phi(Q)H\rangle_{\HS}=2\Tr(Q\Lambda^2H)
 \qquad(H=H^*).
\end{equation}
These assertions follow by summing the two orientations of each pair.

Write $D=\lift h2$, $W=\Lambda^2 h$, $\kappa=G-W$ and
\[
 R=\Phi(\kappa),\quad L=\Tr\kappa^2,\quad S=\Tr(D\kappa^2),\quad
 J=\tfrac12(h\otimes I+I\otimes h^T)-h\otimes h^T,\quad \V=J+R .
\]
We identify a matrix $H$ with the vector of its entries $H_{ij}$.
The quadratic form of $\V$ on a Hermitian matrix $H$ is the variance of $A_H$.
For $\mathsf H_{ij,kl}=\langle a_j^*a_i\psi,a_l^*a_k\psi\rangle$,
normal ordering gives
\begin{equation}\label{eq:var}
 \mathsf H=h\otimes I+\Phi(G)
  =|h\rangle\langle h|+\V+\tfrac12(h\otimes I-I\otimes h^T).
\end{equation}
The last term has vanishing quadratic form on Hermitian matrices.
Subtracting the two extreme sums of $N$ eigenvalues, cancelling common
terms and applying Cauchy--Schwarz shows that the spectral width of
$A_H$ is at most $\sqrt{2N}\|H\|_{\HS}$. The variance is bounded by one quarter of the
squared width. Since $\V$ preserves Hermitian matrices, this proves
$0\le\V\le (N/2)I$ on the complex matrix space.

Let $\sigma=h(I-h)$, $p_j=\Tr h^j$, $p=p_2$, $r=N-p=\Tr\sigma$.
If $r=0$, the maximizing state is a Slater determinant. Suppose henceforth that $r>0$.
Then $\CC(\kappa)=(N-1)h-(Nh-h^2)=-\sigma$, so $L>0$.
Set
\[
 \theta=\frac S{2L},\qquad v=\frac{\Tr(R^2\V)}{4NL},\qquad e=\frac1N .
\]
The trace of $R^2$ is $4L$, since both orders of each input and output
pair occur. In particular $0\le v\le1/2$. We next bound $v$ in terms of $\theta$.

\begin{proposition}\label{prop:cubic}
At the maximizer,
\begin{equation}\label{eq:joint}
 v\le\big(2e+(1-4e)\sqrt{1-2e}\big)\theta\le(1-3e+4e^2)\theta .
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:kernel} the two traces defining $B(\rho_H,\psi)$ sum to
$F\beta$. Both reference marginals $\Gph,R_*$ have squared norm $F$.
Cauchy--Schwarz on their direct sum yields
\[
 \|\Gamma_2(\rho_H)\|_{\HS}^2+\|\Gamma_{N-2}(\rho_H)\|_{\HS}^2
 \ge F\beta^2/2 .
\]
Equations \eqref{eq:vacuum} and \eqref{eq:realign} give
\begin{equation}\label{eq:upper}
 \Phi(Y_*)\le(F/2)|h\rangle\langle h| .
\end{equation}
As in \eqref{eq:var}, the bound extends from Hermitian matrices to their
complex span.

To estimate $G^2+Z$, first observe that
\[
 \CC(G^2)=T_1^*\lift{R_*}mT_1,\qquad
 \CC(Z)=(N-3)T_1^*\lift{\Gph}mT_1 .
\]
For the first identity use $G^2=T_2^*R_*T_2$ and sum the second deletions
of $a_i\psi$. For the second, each surviving pair in an $m$-particle
vector allows $m-2=N-3$ choices of the deleted spectator. Thus
\begin{equation}\label{eq:contraction}
 \CC(G^2+Z)=Fh+(N-4)T_1^*\lift{\Gph}mT_1
 \le \big(F+(N-4)\sqrt{F C_m}\big)h
\end{equation}
by \eqref{eq:kernel} and the induction bound at $m=N-1$.

Put $M=\CC(\kappa^2)$. An orthonormal Hermitian eigenbasis $H_\alpha$
of $R$, with eigenvalues $r_\alpha$, satisfies
\[
 \sum_\alpha r_\alpha^2 H_\alpha^2=\Tr_2 R^2=2M .
\]
Indeed, the $(i,k)$ entry of the partial trace is
$\sum_{j,a,b}\kappa_{ib;ja}\overline{\kappa_{kb;ja}}=2M_{ik}$.
For $Q\ge0$, use $2\Lambda^2H_\alpha\le\lift{H_\alpha^2}2$ in
\eqref{eq:realign}, which in an eigenbasis reduces to $2ab\le a^2+b^2$.
Summing with the weights $r_\alpha^2$ gives
\[
 \Tr\big(R^2\Phi(Q)\big)\le 2\Tr\big(M\CC(Q)\big).
\]
Take $Q=G^2+Z\ge0$. Since $Y_*=FG-Q$ and
$\Phi(G)=R+|h\rangle\langle h|-h\otimes h^T$, tracing \eqref{eq:upper}
against $R^2$ and applying \eqref{eq:contraction} gives
\[
 \Tr R^3+\tfrac12\|Rh\|_{\HS}^2-\Tr\big(R^2(h\otimes h^T)\big)
 \le 2\big(1+(N-4)\sqrt{C_m/F}\big)S ,
\]
where $\Tr(hM)=S$. Each $H_\alpha$ is Hermitian, so the other partial
trace of $R^2$ is $2M^T$. The contribution of
$(h\otimes I+I\otimes h^T)/2$ to $\Tr(R^2\V)$ is therefore $2S$.
Dropping the nonnegative squared norm and dividing by $4NL$ gives
\eqref{eq:joint}, since $C_m/F\le 1-2e$ and $\sqrt{1-2e}\le1-e$.
\end{proof}

\section{Two constraints on a maximizer}\label{sec:constraints}

\subsection{The deletion Gram matrix}

Set $u=L/(Nr)$ and $w=(p-p_3)/r$. We will show
\begin{equation}\label{eq:gramineq}
 4u^2\le(1+4v)u-u\theta,\qquad
 2u\theta\le q_N w,\qquad q_N=\frac{5N-2}{4N-2}\le\frac97 .
\end{equation}
The first inequality retains the covariance term controlled by
Proposition~\ref{prop:cubic}.

In our notation, Christiansen's correlational bound
\cite[Proposition~4]{Christiansen} takes the form
\begin{equation}\label{eq:christ}
 G\le\tfrac N2 I-\tfrac{N-2}{4}D .
\end{equation}
For completeness, let $b^*$ create a unit two-form $\chi$, let
$u_i=[a_i,b^*]$, and put $T=\lift{\Gamma_1(\chi)}N$ in physical coordinates.
The anticommutation relations give $\sum_i u_i^*u_i=2I-T$,
$\sum_i u_i^*a_i=2b$ and $[b,b^*]=I-T$.
Expanding $\sum_i(u_i-\alpha a_i b^*)^*(u_i-\alpha a_i b^*)\ge0$
at $\alpha=2/(N+2)$ yields $2I-T\ge4bb^*/(N+2)$.
Commuting $b$ past $b^*$ and taking expectations gives
\eqref{eq:christ} after conjugation to deletion coordinates.

Define the rectangular matrix $B_{ij,k;p}=\kappa_{ij;pk}$ for $i<j$.
Then $B^*B=M$. For a one-body matrix $X$ put
\[
 (U_pX)_{ij,k}=\delta_{ip}X_{jk}-\delta_{jp}X_{ik},\qquad
 \mathcal U(Q)=\sum_p U_p Q U_p^*,\qquad J_1 e_p=U_p h .
\]
We claim
\begin{equation}\label{eq:block}
 \begin{pmatrix}\sigma&B^*\\ B&K\end{pmatrix}\ge0,\qquad
 K=(G-D/2)\otimes I+\mathcal U(\V).
\end{equation}
To verify this, take the Gram matrix of the three families
\[
 (a_p\psi,\overline{a_p^*\psi}),\qquad (a_p\psi,0),\qquad
 (a_k^*a_j a_i\psi,\overline{a_i^*a_j^*a_k\psi})
\]
in the direct sum of the $(N-1)$-particle space and the conjugate of
the $(N+1)$-particle space. The first family is orthonormal.
Writing $P=a_i^*a_j^*$ and $\langle\cdot\rangle$ for expectation in $\psi$,
the $(3,2)$ block entry is $\langle P a_k a_p\rangle=G_{ij;pk}$.
The conjugate summand reverses the inner product, so the $(3,1)$ block
entry is
\[
 \langle P a_k a_p+a_p P a_k\rangle
 =\delta_{pi}\langle a_j^*a_k\rangle-\delta_{pj}\langle a_i^*a_k\rangle
 =(J_1)_{ij,k;p}.
\]
For the last diagonal block, with $Q=a_m a_l$, use
$\{P a_k,a_n^*Q\}=\delta_{kn}PQ+a_n^*[Q,P]a_k$. The scalar part of
$[Q,P]$ is $\delta_{li}\delta_{mj}-\delta_{lj}\delta_{mi}$, and the
quadratic part is
\[
 -\delta_{li}a_j^*a_m+\delta_{mi}a_j^*a_l+
   \delta_{lj}a_i^*a_m-\delta_{mj}a_i^*a_l .
\]
Substitution yields $(G-D)\otimes I+I\otimes h^T+\mathcal U(\mathsf H)$.
Projecting out the first family subtracts the Gram matrix of $(h,J_1)$.
Using \eqref{eq:var} and
\[
 \mathcal U(|h\rangle\langle h|)=J_1J_1^*,\quad
 \mathcal U(h\otimes I)=D\otimes I,\quad
 \mathcal U(I\otimes h^T)=2I\otimes h^T
\]
gives \eqref{eq:block}.

Since $\mathcal U(I)=2I$ and $\V\le(N/2)I$, \eqref{eq:christ} gives
$K\le(3N/2)I-(N/4)D\otimes I$. On the other hand
$\mathsf H\le N(h\otimes I)$ by Cauchy--Schwarz over the $N$ slots of
the one-body lift. Applying this before substituting \eqref{eq:var} gives
\[
 K\le\tfrac N2 I+\tfrac{3N-2}{4}D\otimes I+I\otimes h^T .
\]
Giving this last bound weight $N/(4N-2)$ cancels the $D$ terms in the
convex combination. Thus $K\le q_N NI$, and the Schur complement in
\eqref{eq:block} gives $M\le q_N N\sigma$. Taking the trace against $h$
gives $S\le q_N N(p-p_3)$, the second inequality in \eqref{eq:gramineq}.

For the first inequality in \eqref{eq:gramineq}, the Schur complement gives
$B^*(K+\epsilon I)^{-1}B\le\sigma$ for $\epsilon>0$.
Apply Hilbert--Schmidt Cauchy--Schwarz to $(K+\epsilon I)^{\pm1/2}B$
and let $\epsilon\downarrow0$. Since $\Tr M=2L$,
\[
 4L^2\le r\Tr(B^*KB)
 \le r\big(NL-\tfrac N2 S+\Tr(R^2\V)\big).
\]
Here $\Tr(B^*(D\otimes I)B)=2S$ by summing over signed pairs, and
$\Tr(B^*\mathcal U(\V)B)=\Tr(R^2\V)$ because
$(U_p^* B)_{jk;l}=\kappa_{pj;lk}=R_{jk,lp}$. Dividing by $N^2r^2$
proves \eqref{eq:gramineq}.

\subsection{Variation within the occupied space}

Let $A=\lift hN$, $A'=\lift{h^2}N$ and $V=\operatorname{Var}_\psi A$.
Here we use the real diagonal natural orbital matrix $h$. Put
\[
 t=p/N,\qquad x=V/(Nr),\qquad
 c=\|[D,G]\|_{\HS}^2/(Nr) .
\]
Draw a configuration $I$ with probability $|\psi_I|^2$, and set
\[
 A_I=\sum_{i\in I}\lambda_i,\quad
 W_I=N\sum_{i\in I}\lambda_i^2-A_I^2,\quad
 y=\E W_I/(Nr).
\]
Since $\E A_I=p$ and $\E W_I=Np_3-p^2-V$, we have $y=t-x-w\ge0$.
The lift of $W=\Lambda^2 h$ is $(A^2-A')/2$. Hence
$2\Tr(W\kappa)=V-p_3+p_4$ and $F=(p^2+p_4)/2+V-p_3+L$.
Using $F\ge C_N$ and
$N-2p_3+p_4=\sum_i\lambda_i(1-\lambda_i)(1+\lambda_i-\lambda_i^2)
\le5r/4$, we obtain
\begin{equation}\label{eq:height}
 x\ge z:=\frac{1+t}2-u-\frac5{8N}.
\end{equation}

We next bound $c$ by the spread $W_I$ of occupations within a configuration.
Write $\Gph=XX^*$ with $X_{I,J}=\langle e_J,a_I\psi\rangle$ for pairs $I$
and $(N-2)$-sets $J$. Let $D'$ have diagonal entries
$2\sum_{j\in J}\lambda_j/(N-2)$ and put $X_0=DX-XD'$.
For an occupied $N$-set $T$ write $\xi_i=\lambda_i-A_T/N$. Then
\[
 \sum_{i<j\in T}(\xi_i+\xi_j)^2=(N-2)\sum_{i\in T}\xi_i^2
       =\frac{N-2}{N}W_T .
\]
The difference between the pair sum and twice the spectator average is
$N(\xi_i+\xi_j)/(N-2)$. Thus $\|X_0\|_{\HS}^2=N\E W_T/(N-2)$.
Since $[D,\Gph]=X_0X^*-XX_0^*$ and $\|X\|_{\op}^2\le N/2$,
\begin{equation}\label{eq:spread}
 c\le\frac{2N^2}{N-2}y .
\end{equation}

For the converse constraint, put $\zeta=(A-p)\psi$,
$C=\Gamma_2(|\zeta\rangle\langle\psi|)$ and $H_0=(C+C^*)/2$.
Stationarity in the directions $\zeta$ and $i\zeta$ gives $\Tr(\Gph C)=0$.
The second derivative along the normalized straight-line variation in the direction $\zeta$ is
\[
 2\|C+C^*\|_{\HS}^2+4\Tr(\Gph\Gamma_2(\zeta))-4F\|\zeta\|^2\le0 .
\]
In the direction $i\zeta$ this derivative vanishes, since the orbit
$e^{is(A-p)}\psi$ preserves purity. Only the first term changes, becoming
$2\|C-C^*\|_{\HS}^2$. Differentiating the marginal along the orbit gives
$C-C^*=[D,\Gph]$. Hence $2\|H_0\|_{\HS}\le\|[D,G]\|_{\HS}$.

The lift of $W$ gives
$\Cov(A,A^2-A')=2\Tr(W H_0)=-2\Tr(\bar\kappa H_0)$.
Since $\Tr(\Gph H_0)=0$, we may replace $\bar\kappa$ by its projection orthogonal to $\Gph$. The squared norm left after projection is
\[
 L-\frac{(L+\Tr(W\kappa))^2}{F}
 =\frac{L\Tr W^2-(\Tr(W\kappa))^2}{F}
 \le\frac{(p^2-p_4)L}{N(N-1)}.
\]
Consequently
\[
 |\Cov(A,A^2-A')|\le
 \sqrt{\frac{(p^2-p_4)L}{N(N-1)}}\,\|[D,G]\|_{\HS}.
\]
For a lower bound use $p\,\E A_I^3\ge(\E A_I^2)^2$, giving
$\Cov(A,A^2)\ge pV+V^2/p$. On a natural orbital determinant, $A^2-A'$ takes the value
$(1-1/N)A_I^2-W_I/N$. Since $A_I\le\sqrt{Np}$,
$\Cov(A_I,W_I)\le N(\sqrt t-t)\E W_I$. Finally $p_4\ge Nt^3$
by Jensen's inequality with weights $\lambda_i/N$. Dividing the
covariance bounds by $Nr$ gives
\begin{equation}\label{eq:cov}
 (N-1)\left(tx+\frac{1-t}{t}x^2\right)-(\sqrt t-t)y
 \le t\sqrt{\frac{N-t}{N-1}u c}.
\end{equation}

\section{Completion of the induction}\label{sec:finish}

We reduce the remaining inequalities to a single polynomial inequality on a cube. Set
$e=1/N$ as before and $B_e=1-3e+4e^2\ge1/2$.
Divide the first inequality in \eqref{eq:gramineq} by $u>0$ and use
\eqref{eq:joint} and $v\le1/2$. We obtain
\[
 4u\le 1+4\min\{1/2,B_e\theta\}-\theta .
\]
The right side is largest at $\theta=1/(2B_e)$. Also
$4u-1\le(4B_e-1)\theta$ and $2u\theta\le9w/7$. It follows that
\begin{equation}\label{eq:cap}
 0<u\le u_*=\frac{6B_e-1}{8B_e},\qquad
 w\ge k u(u-1/4),\qquad k=\frac{56}{9(4B_e-1)} .
\end{equation}
Thus $Y=t-z-ku(u-1/4)\ge y\ge0$ by \eqref{eq:height}.

The function $tx+(1-t)x^2/t$ is nonnegative and its tangent at $x=t/4$
gives the lower bound $(1+t)z/2-t(1-t)/16$ for $x\ge z$.
Divide \eqref{eq:cov} by $N$. Use $1-e\ge3/4$,
$e(\sqrt t-t)\le1/16$, $(1-et)/(1-e)\le(4-t)/3$, and
$c/N^2\le 2ey/(1-2e)\le4eY$ from \eqref{eq:spread}. Then
\[
 \tfrac34\left((1+t)z/2-t(1-t)/16\right)-Y/16
 \le t\sqrt{4e(4-t)uY/3}.
\]
With $g=1/4+e$, the right side is at most $gt^2u+e(4-t)Y/(3g)$
by the arithmetic--geometric mean inequality. We conclude that
\begin{equation}\label{eq:P}
 P:=\tfrac34\left((1+t)z/2-t(1-t)/16\right)-gt^2u
      -\left(\tfrac1{16}+\frac{e(4-t)}{3g}\right)Y\le0 .
\end{equation}

\begin{lemma}\label{lem:sign}
For $0\le e\le1/4$, $0\le u\le u_*(e)$ and $0\le t\le1$,
one has $P-Y/12>0$.
\end{lemma}
\begin{proof}
Set $E=4e$, $U=u/u_*$ and $T=t$. All three variables lie in $[0,1]$.
Clearing denominators gives
\[
 Q=13824 S_0(b-1)b^2(P-Y/12),
\]
where $b=4B_e\ge2$ and the integer polynomial $Q$ is given by
\begin{equation}\label{eq:poly}
\begin{aligned}
 b&=4-3E+E^2,\qquad W_0=U(3b-2),\qquad S_0=1+E,\\
 Z_0&=16b(1+T)-8W_0-5Eb,\\
 Y_1&=9(b-1)b(32bT-Z_0)-112W_0(W_0-b),\\
 D_1&=7S_0+16E(4-T),\\
 Q&=162S_0(b-1)b\big((1+T)Z_0-4bT(1-T)\big)\\
  &\quad-864 S_0^2(b-1)bT^2 W_0-D_1Y_1 .
\end{aligned}
\end{equation}
Its multidegree in $(E,U,T)$ is $(8,2,2)$. On each box below, rescale
the indicated $U$ and $T$ intervals affinely to $[0,1]$ and keep $E$
in $[0,1]$. If $c_{ijk}$ are the resulting power coefficients, the
tensor Bernstein coefficients are
\[
 \beta_{IJK}=\sum_{i\le I,\,j\le J,\,k\le K} c_{ijk}
 \frac{\binom I i\binom J j\binom K k}{\binom 8 i\binom 2 j\binom 2 k}.
\]
The formula follows by applying the binomial theorem in each variable.
Substitution of \eqref{eq:poly} gives
\[
\begin{array}{c@{\qquad}c@{\qquad}r}
 \toprule
 U\text{ interval}& T\text{ interval}& \min\beta_{IJK}\\\midrule
 {[0,1/2]}&[0,1/2]&4032\\
 {[0,1/2]}&[1/2,1]&2556\\
 {[1/2,3/4]}&[0,1/2]&2080\\
 {[1/2,5/8]}&[1/2,1]&744\\
 {[5/8,3/4]}&[1/2,1]&640\\
 {[3/4,1]}&[0,1]&1032\\\bottomrule
\end{array}
\]
The six boxes cover $[0,1]^3$. Since the Bernstein basis functions are
nonnegative and sum to one on each box, we obtain $Q\ge640$. The prefactor
of $P-Y/12$ is positive, which proves the claim.
\end{proof}

Since $Y\ge0$, Lemma~\ref{lem:sign} contradicts \eqref{eq:P}. Thus every
maximizing vector of finite orbital support has $r=0$ and is a Slater
determinant. By Proposition~\ref{prop:compact}, the supremum is attained
and every maximizing vector on a separable infinite-dimensional space
has finite orbital support. Hence $\mn_N=C_N$, and the same characterization
of maximizing vectors holds in both settings. This closes the induction.

\begin{proof}[Proof of Theorem~\ref{th:main}]
For a spectral decomposition $\rho=\sum_i q_i|\psi_i\rangle\langle\psi_i|$,
put $G_i=\Gamma_2(\psi_i)$. The identity
\[
 \sum_i q_i\|G_i\|_{\HS}^2-\|\Gamma_2(\rho)\|_{\HS}^2
 =\tfrac12\sum_{i,j}q_iq_j\|G_i-G_j\|_{\HS}^2
\]
also holds for countably many terms, since $\|G_i\|_{\HS}^2\le C_N$.
Equality in the purity bound requires every component with $q_i>0$ to
attain the bound and all corresponding $G_i$ to coincide. For $N\ge3$,
these components are Slater determinants. Contracting $G_i$ gives
$(N-1)\Gamma_1(\psi_i)$, so they share the same occupied subspace and
span the same line in $\Lambda^N\HH$. For $N=2$, the marginal is $\rho$
itself, and purity one is equivalent to rank one.

\begin{samepage}
For the positive eigenvalues $s_i$ of $\gamma_2$, Jensen's inequality
with weights $s_i$ yields
\[
 S(\gamma_2)=-\sum_i s_i\log s_i
 \ge-\log\sum_i s_i^2\ge\log C_N ,
\]
even when the entropy is infinite. Equality in the entropy bound forces
equality in the purity bound. Conversely, the trace-one two-particle
marginal of any purity maximizer has $C_N$ equal nonzero eigenvalues
and hence entropy $\log C_N$.
\end{samepage}
\end{proof}

\backmatter
\section*{Acknowledgments}
I used OpenAI Codex to develop and check the proofs, write the Python and
Lean~4 code and prepare the manuscript.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} This research received no external funding.

\noindent\textbf{Competing interests.} The author has no competing interests.

\noindent\textbf{Data and code availability.}
Online Resource~1 computes and verifies the Bernstein coefficients in
Lemma~\ref{lem:sign} by two exact rational calculations.
Online Resource~2 provides a Lean~4 proof of Theorem~\ref{th:main},
including all equality cases. The formal proof derives \eqref{eq:vacuum}
in a spectral basis at fixed orbital dimension, whereas
Section~\ref{sec:rotation} derives it by rotating occupied orbitals into
empty ones. In separable infinite dimensions, the formal proof obtains
the bounds by finite-dimensional compression. It treats equality for
$N=2$ directly and uses a near-equality estimate uniform in the number
of orbitals for $N\ge3$.

\end{document}